\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Three questions on the initial non-repetitive complexity of infinite words}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{question}{Question}
\numberwithin{equation}{section}

\newcommand{\inrc}{\operatorname{inrc}}
\newcommand{\bx}{{\mathbf x}}
\newcommand{\by}{{\mathbf y}}
\newcommand{\bz}{{\mathbf z}}
\newcommand{\br}{{\mathbf r}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Initial non-repetitive complexity]{Three questions on the initial non-repetitive complexity of infinite words}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{68R15, 37B10}
\keywords{combinatorics on words, initial non-repetitive complexity, squarefree word, ruler sequence, factor complexity}

\begin{document}

\begin{abstract}
For an infinite word $\mathbf x$ let $\operatorname{inrc}_{\mathbf x}(n)$ be the number of factors of length $n$ that one
sees, reading $\mathbf x$ from left to right, before one of them occurs for the second time. Nicholson and Rampersad
studied this initial non-repetitive complexity and asked how slowly it can grow for squarefree words. We show that for
every infinite squarefree word $\mathbf x$ and every $N\ge1$ there is an $n$ with $N\le n\le2N-1$ and
$\operatorname{inrc}_{\mathbf x}(n)\ge2n$. So the upper limit of $\operatorname{inrc}_{\mathbf x}(n)/n$ is at least $2$,
and in this sense their examples are optimal. The ruler word $0102010301020104\cdots$ satisfies
$\operatorname{inrc}_{\mathbf x}(n)\le2n$ for all $n$. We prove that it is the only infinite squarefree word with this
property, up to the names of the letters, which answers another of their questions. The proofs compare successive
repetitions and use only the definition of a square. The third question is about words with
$\operatorname{inrc}_{\mathbf x}(n)=\Theta(n^d)$. We construct such words for every integer $d\ge1$, and we show that the
number of all their factors of length $n$ can have every order of growth that is at least $n^d$ and occurs for some
infinite word over a finite alphabet.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The function}

Let $\bx=x_0x_1x_2\cdots$ be an infinite word over a finite or infinite alphabet. The \emph{factor} of length $n$ at
position $i$ is the word $x_ix_{i+1}\cdots x_{i+n-1}$. For $n\ge1$ let $\inrc_\bx(n)$ be the largest $m$ such that the
factors of length $n$ at the positions $0,1,\dots,m-1$ are pairwise different. In other words, $\inrc_\bx(n)$ is the
smallest $j$ such that the factor of length $n$ at position $j$ has already occurred at a position $i<j$. If there is
no such $j$, which is possible only over an infinite alphabet, we put $\inrc_\bx(n)=\infty$.

This function was introduced by Moothathu \cite{Mo} and independently by Bugeaud and Kim \cite{BK}, who work with the
length $r(n,\bx)=\inrc_\bx(n)+n$ of the shortest prefix that contains two occurrences of a factor of length $n$.
Nicholson and Rampersad \cite{NR} call it the \emph{initial non-repetitive complexity}. They compute it for the
Thue-Morse, the Fibonacci and the Tribonacci word, and study it for squarefree words. Formulas for larger classes of
words are due to Medkov\'a, Pelantov\'a and Vandomme \cite{MPV} and to Peltom\"aki \cite{Pe}. Clearly
$\inrc_\bx(n)\le c_\bx(n)$, where $c_\bx(n)$ is the \emph{factor complexity}, the number of all different factors of
$\bx$ of length $n$.

A \emph{square} is a word $ww$ with a nonempty word $w$, and a word is \emph{squarefree} if none of its factors is a
square. If $\bx$ is squarefree and the same factor of length $n$ occurs at the positions $i<j$, then $j-i>n$, because
otherwise $x_i\cdots x_{j-1}$ would be followed by a copy of itself. Hence
\begin{equation}\label{eq:trivial}
  \inrc_\bx(n)\ge n+1\qquad\text{for every infinite squarefree word $\bx$ and all $n\ge1$.}
\end{equation}

Our main example is the \emph{ruler word} $\br=0102010301020104\cdots$, in which the letter $r_t$ is the exponent of
the largest power of $2$ that divides $t+1$. It is the limit of the words $Z_k$, where $Z_0$ is empty and
$Z_{k+1}=Z_k\,k\,Z_k$, and it is the lexicographically least infinite squarefree word over the alphabet
$\{0,1,2,\dots\}$ \cite{GS}. Table~\ref{tab:ruler} shows the first values of $\inrc_\br$. We have $\inrc_\br(n)=2^k$
for $2^{k-1}\le n<2^k$, see Lemma~\ref{lem:ruler}. So $\inrc_\br(n)\le2n$ for all $n$, with equality exactly for the
powers of $2$.

\begin{table}[ht]
\centering
\begin{tabular}{l*{16}{r}}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16\\
\midrule
$\inrc_\br(n)$ & 2 & 4 & 4 & 8 & 8 & 8 & 8 & 16 & 16 & 16 & 16 & 16 & 16 & 16 & 16 & 32\\
$2n$ & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 & 20 & 22 & 24 & 26 & 28 & 30 & 32\\
\bottomrule
\end{tabular}
\caption{The initial non-repetitive complexity of the ruler word.}
\label{tab:ruler}
\end{table}

\subsection{The questions}

Nicholson and Rampersad end their paper with five open questions. The first four are, in our words, the following.

\begin{question}\label{q:one}
If $\limsup_{n\to\infty}\inrc_\bx(n)/n<1/(1+\varphi^2)$, where $\varphi$ is the golden ratio, then $\bx$ is ultimately
periodic \cite[Theorem 1]{NR}. Is this constant best possible? Can it be replaced by $1$?
\end{question}

\begin{question}\label{q:two}
Is there an infinite word with $\inrc_\bx(n)=\Theta(n^d)$ for every positive integer $d$? What are the possibilities
for the factor complexity of such a word?
\end{question}

\begin{question}\label{q:three}
Is the ruler word the only infinite squarefree word, up to a permutation of the alphabet, with $\inrc_\bx(n)\le2n$ for
all $n$?
\end{question}

\begin{question}\label{q:four}
Are the squarefree words in \cite[Section 7]{NR} optimal, or are there squarefree words whose initial non-repetitive
complexity grows more slowly?
\end{question}

The words in Question~\ref{q:four} are the ruler word, a word over five letters and a word over three letters. For
these words the lower limit of $\inrc_\bx(n)/n$ is $1$, and the upper limit is at most $2$. The fifth question is
about the similar function where one may begin to read the word at any position. We do not consider it here.

Question~\ref{q:one} was answered by Bugeaud and Kim: a word $\bx$ is ultimately periodic if and only if
$r(n,\bx)\le2n$, that is, $\inrc_\bx(n)\le n$, for all sufficiently large $n$ \cite[Theorem 2.3]{BK}. So the constant
can be replaced by $1$, and by no larger number, because the upper limit is $1$ for the Fibonacci word
\cite[Section 3]{NR}, which is not ultimately periodic. We know of no earlier answer to the other three questions.

\subsection{Results}

\begin{theorem}\label{thm:lower}
Let $\bx$ be an infinite squarefree word and let $N\ge1$ be an integer. Then there is an integer $n$ with
$N\le n\le2N-1$ and $\inrc_\bx(n)\ge2n$.
\end{theorem}

Hence the upper limit of $\inrc_\bx(n)/n$ is at least $2$ for every infinite squarefree word, while the lower limit is
at least $1$ by \eqref{eq:trivial}. So both limits are as small as possible for the words in Question~\ref{q:four},
and the upper limit is equal to $2$. In the sense of these limits the examples are optimal, and this is our answer to
the question. The number $2N-1$ in the theorem is best possible for every $N$, see the end of Section~\ref{sec:lower}.

\begin{theorem}\label{thm:unique}
Let $K\ge1$, and let $\bx$ be an infinite squarefree word with $\inrc_\bx(n)\le2n$ for $1\le n\le2^K-1$. Then the
first $2^{K+1}-1$ letters of $\bx$ are, up to the names of the letters, those of the ruler word. In particular, the
ruler word is, up to the names of the letters, the only infinite squarefree word with $\inrc_\bx(n)\le2n$ for all
$n\ge1$.
\end{theorem}

So the answer to Question~\ref{q:three} is yes. It follows that no squarefree word over a finite alphabet satisfies
$\inrc_\bx(n)\le2n$ for all $n$.

\begin{theorem}\label{thm:growth}
Let $d\ge1$ be an integer, and let $\bz$ be an infinite word over a finite alphabet with at least two letters. There
are an infinite word $\by$ over the same alphabet and a constant $C$ such that $\inrc_\by(n)=\Theta(n^d)$, and
$c_\bz(n)\le c_\by(n)\le c_\bz(n)+Cn^d$ for all $n\ge1$.
\end{theorem}

This answers the first part of Question~\ref{q:two}. For the second part, note that $\inrc_\by(n)\le c_\by(n)$. So the
factor complexity of such a word is at least of the order $n^d$. The theorem says that this is the only restriction on
its order of growth: if $c_\bz(n)\ge\alpha n^d$ for all $n$ with a constant $\alpha>0$, then
$c_\by(n)=\Theta(c_\bz(n))$. There are two extreme cases. For $\bz=000\cdots$ we get $c_\by(n)=\Theta(n^d)$, and if
all words over the alphabet are factors of $\bz$, then they are factors of $\by$ too. For $d=1$ these cases are close
to what was known, see \cite[Theorem 10 and Proposition 3]{NR} and \cite[Section 2]{BK}. For words with
$\liminf\inrc_\bx(n)/n\ge1$ Cappallo \cite{Ca} found the two smallest possible values of $\limsup c_\bx(n)/n$.

\subsection{The idea of the proofs}

For the first two theorems we follow the first repetitions in a squarefree word. We take the first repeated factor of
some length, extend both occurrences to the right as long as they agree, say to the length $e$, and go on with the
first repeated factor of length $e+1$. If two successive repetitions have different distances $p$ and $p'$, then they
cannot overlap much, because otherwise there would be a square. This leaves four cases, see Table~\ref{tab:cases}. If
$\inrc_\bx(n)<2n$, only one of them is possible, and in this case the right end of the repeated factor moves to the
left while its length grows. This cannot go on for long. For the third theorem we insert prefixes of $\bz$, rarely,
into a word with small complexity.

\section{Successive repetitions}\label{sec:runs}

In this section $\bx$ is an infinite squarefree word. For integers $0\le a\le b$ let $\bx[a,b)$ be the word
$x_ax_{a+1}\cdots x_{b-1}$, and let $[a,b)$ be the set of the positions $a,a+1,\dots,b-1$. We use that $\bx$ is
squarefree only in the following form.
\begin{equation}\label{eq:square}
  \text{If $p\ge1$, then $x_t=x_{t+p}$ cannot hold for $p$ successive positions $t$.}
\end{equation}
Indeed, if it holds for all $t\in[a,a+p)$, then $\bx[a,a+p)=\bx[a+p,a+2p)$, and $\bx$ contains a square.

Let $N\ge1$ and $e_0=N-1$. Suppose that $e_{k-1}$ is defined for some $k\ge1$ and that $\inrc_\bx(e_{k-1}+1)$ is
finite. Then we put $j_k=\inrc_\bx(e_{k-1}+1)$. There is exactly one position $i_k<j_k$ at which the same factor of
length $e_{k-1}+1$ occurs as at $j_k$. Let $p_k=j_k-i_k$, and let $e_k$ be the largest integer $e$ with
$\bx[i_k,i_k+e)=\bx[j_k,j_k+e)$. By \eqref{eq:square} it exists, and $e_k\le p_k-1$. We call the triple
$(i_k,p_k,e_k)$ the $k$th \emph{run} from $N$, and we put $M_k=i_k+e_k$. The construction gives
\begin{gather}
  e_{k-1}+1\le e_k\le p_k-1,\label{eq:length}\\
  i_k+p_k=j_k=\inrc_\bx(e_{k-1}+1)\le j_{k+1},\label{eq:order}\\
  x_t=x_{t+p_k}\ \text{ for all $t\in[i_k,M_k)$, but not for $t=M_k$.}\label{eq:run}
\end{gather}
The inequality in \eqref{eq:order} holds because $\inrc_\bx$ is non-decreasing: a repeated factor of length $n+1$
begins with a repeated factor of length $n$. For example, the runs from $1$ in the ruler word are $(0,2,1)$,
$(0,4,3)$, $(0,8,7)$, and so on.

\begin{lemma}\label{lem:steps}
Let $(i,p,e)$ and $(i',p',e')$ be two successive runs from $N$, and let $M=i+e$, $M'=i'+e'$ and $j'=i'+p'$. Then
exactly one of the conditions in Table~\ref{tab:cases} is true, and it implies the conclusion and the consequence in
the same row.
\end{lemma}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cllll@{}}
\toprule
case & \multicolumn{2}{l}{condition} & conclusion & consequence\\
\midrule
(a) & $p'>p$ & $i'\ge i$ & $j'\ge i+e+p+1$ & $j'\ge2e+2$, equality only if $i=0$, $p=e+1$\\
(b) & $p'>p$ & $i'<i$, $M'\ge M$ & $p'\ge p+e+1$ & $j'\ge2e+2$, equality only if $i'=0$, $p=e+1$\\
(c) & $p'>p$ & $i'<i$, $M'<M$ & none & none\\
(d) & $p'\le p$ & & $i'\ge i+e+1$ & $j'\ge2e+3$\\
\bottomrule
\end{tabular}
\caption{The four cases for a run $(i,p,e)$ and the next run $(i',p',e')$.}
\label{tab:cases}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.8cm]
  \fill[black!20] (2.5,1.6) rectangle (4,2);
  \fill[black!20] (7.5,1.6) rectangle (9,2);
  \draw (0.5,1.6) rectangle (4,2);
  \draw (5.5,1.6) rectangle (9,2);
  \node[above] at (0.5,2) {$i$};
  \node[above] at (4,2) {$M$};
  \node[above] at (5.5,2) {$i+p$};
  \node[above] at (9,2) {$M+p$};
  \fill[black!20] (2.5,0) rectangle (4,0.4);
  \fill[black!20] (9.5,0) rectangle (11,0.4);
  \draw (2.5,0) rectangle (6.5,0.4);
  \draw (9.5,0) rectangle (13.5,0.4);
  \node[below] at (2.5,0) {$i'$};
  \node[below] at (6.5,0) {$M'$};
  \node[below] at (9.5,0) {$i'+p'$};
  \node[below] at (13.5,0) {$M'+p'$};
  \draw[dotted] (2.5,0.4) -- (2.5,1.6);
  \draw[dotted] (4,0.4) -- (4,1.6);
  \draw[dotted] (7.5,1.6) -- (7.5,0.8);
  \draw[dotted] (9.5,0.4) -- (9.5,1.2);
  \draw[<->] (7.5,1) -- (9.5,1);
  \node[below] at (8.5,1) {$p'-p$};
\end{tikzpicture}
\caption{Two successive runs in case (a). Above are the two equal factors of the first run, below those of the second
run. The common part of the boxes on the left (gray) has copies at the distances $p$ and $p'$. If it had $p'-p$ or more
positions, these two copies would contain a square.}
\label{fig:runs}
\end{figure}

\begin{proof}
It is clear that exactly one of the conditions is true. We first prove the conclusions.

\smallskip
\emph{Cases} (a) \emph{and} (b). Let $p'>p$ and $q=p'-p$. If a position $t$ lies in $[i,M)$ and in $[i',M')$, then
\eqref{eq:run} gives $x_{t+p}=x_t=x_{t+p'}$, that is, $x_s=x_{s+q}$ for $s=t+p$, see Figure~\ref{fig:runs}. By
\eqref{eq:square} this is not possible for $q$ successive positions. So $[i,M)$ and $[i',M')$ have at most $q-1$
common positions.

Let $i'\ge i$. Then $M'=i'+e'>i+e=M$ by \eqref{eq:length}, and $[i',M)$ is the common part if $i'<M$. So
$M-i'\le q-1$, which is also true if $i'\ge M$. This gives $j'=i'+p'\ge M-q+1+p'=i+e+p+1$.

Let $i'<i$ and $M'\ge M$. Then all $e$ positions of $[i,M)$ are common positions. So $e\le q-1$, and
$p'=p+q\ge p+e+1$.

\smallskip
\emph{Case} (d). Let $p'\le p$ and $q=p-p'$. By \eqref{eq:order} we have $i'+p'\ge i+p$, that is, $i'\ge i+q$. Since
$e'>e$, this implies $M'>M+q$. Suppose that $i'\le M$. If $q=0$, then $M$ lies in $[i',M')$, and \eqref{eq:run} for
the second run gives $x_M=x_{M+p}$, in contradiction to \eqref{eq:run} for the first run. Let $q\ge1$. For every
$t\in[i',M+q)$ we have $t\in[i',M')$ and $t-q\in[i,M)$, and \eqref{eq:run} gives $x_t=x_{t+p'}=x_{(t-q)+p}=x_{t-q}$.
Because of $i'\le M$ these are at least $q$ successive positions, in contradiction to \eqref{eq:square}. Hence
$i'\ge M+1=i+e+1$.

\smallskip
\emph{The consequences.} By \eqref{eq:length} we have $p\ge e+1$ and $p'\ge e'+1\ge e+2$. In case (a) we get
$j'\ge i+e+(e+1)+1\ge2e+2$, with equality only if $i=0$ and $p=e+1$. In case (b) we get
$j'=i'+p'\ge i'+(e+1)+e+1\ge2e+2$, with equality only if $i'=0$ and $p=e+1$. In case (d) we get
$j'=i'+p'\ge(e+1)+(e+2)$.
\end{proof}

All four cases occur. For example, in the squarefree word $0\,1\,2\,3\,0\,1\,4\,2\,3\,0\,1\,2\,3\,0\,5\,6\,7\cdots$,
which continues with new letters, the first two runs from $4$ are $(2,5,4)$ and $(0,9,5)$. This is case (c).

\section{Proof of Theorem~\ref{thm:lower}}\label{sec:lower}

Suppose that $\inrc_\bx(n)\le2n-1$ for all $n$ with $N\le n\le2N-1$. We consider the runs from $N$ up to the first one
with $e_K\ge2N-1$. They exist, because $\inrc_\bx(e_{k-1}+1)$ is finite as long as $e_{k-1}\le2N-2$, and because the
numbers $e_k$ increase with $k$. By \eqref{eq:order} and the assumption,
\begin{equation}\label{eq:jk}
  j_k=\inrc_\bx(e_{k-1}+1)\le2e_{k-1}+1\qquad(1\le k\le K).
\end{equation}
Let $1\le k<K$, and let $(i,p,e)$ and $(i',p',e')$ be the runs with the numbers $k$ and $k+1$. Then $j'\le2e+1$, and
the consequences in Table~\ref{tab:cases} show that only case (c) is possible. So $M_{k+1}<M_k$ for all $k<K$. With
\eqref{eq:length} and \eqref{eq:jk} for $k=1$ we get
\begin{equation}\label{eq:chain}
  e_K\le M_K\le M_1=i_1+e_1\le i_1+p_1-1=j_1-1\le2e_0=2N-2 .
\end{equation}
This contradicts $e_K\ge2N-1$, and Theorem~\ref{thm:lower} is proved.

\smallskip
\emph{The number $2N-1$ is best possible.} Let $N\ge2$, let $u$ be a word of $2N-2$ different letters, and let $a$ be
another letter. Let $\bx$ begin with $uau$ and continue with new letters. This word is squarefree: a square would be
contained in $uau$, which has the length $4N-3$, and it would have the length $4N-2$, because letters are repeated
only at the distance $2N-1$. Since $u$ occurs at the positions $0$ and $2N-1$, we have $\inrc_\bx(n)\le2N-1<2n$ for
$N\le n\le2N-2$.

Conversely, let $\bx$ be any infinite squarefree word with $\inrc_\bx(n)\le2n-1$ for $N\le n\le2N-2$. We take the runs
from $N$ up to the first one with $e_K\ge2N-2$. As above we get \eqref{eq:chain}, now with equality everywhere. Hence
$K=1$, $i_1=0$, $e_1=2N-2$ and $p_1=2N-1$. So $\bx$ begins with $uau$ for a word $u$ of length $2N-2$ and a letter
$a$.

\section{Proof of Theorem~\ref{thm:unique}}\label{sec:unique}

\begin{lemma}\label{lem:ruler}
The ruler word $\br$ is squarefree, and $\inrc_\br(n)=2^k$ for $k\ge1$ and $2^{k-1}\le n<2^k$.
\end{lemma}

It is well known that $\br$ is squarefree \cite{GS}, and $n<\inrc_\br(n)\le2n$ was proved in \cite[Theorem 33]{NR}.

\begin{proof}
The letter $k$ occurs only once in $Z_{k+1}=Z_k\,k\,Z_k$. So a square in $Z_{k+1}$ would be contained in $Z_k$, and by
induction there is none. The word $Z_k$ has length $2^k-1$ and occurs in $\br$ at the positions $0$ and $2^k$. This
gives $\inrc_\br(n)\le2^k$ for $n<2^k$. Now let $n\ge2^{k-1}$ and $0\le j<2^k$. Exactly one of the numbers
$j+1,\dots,j+2^{k-1}$ is a multiple of $2^{k-1}$. It is less than $3\cdot2^{k-1}$, so it is $2^{k-1}$ or $2^k$.
Therefore the factor of length $2^{k-1}$ at position $j$ contains exactly one letter that is greater than $k-2$,
namely the letter $k-1$ at position $2^{k-1}-1$ or the letter $k$ at position $2^k-1$. So this factor determines $j$.
Hence the first $2^k$ factors of length $2^{k-1}$ are pairwise different, and
$\inrc_\br(n)\ge\inrc_\br(2^{k-1})\ge2^k$.
\end{proof}

Let $K\ge1$ and $m=2^K-1$, and let $\bx$ be an infinite squarefree word with $\inrc_\bx(n)\le2n$ for $1\le n\le m$. We
consider the runs from $1$ up to the first one with $e_T\ge m$. As in Section~\ref{sec:lower} they exist, and
$j_k\le2e_{k-1}+2$ for $1\le k\le T$. So for two successive runs $(i,p,e)$ and $(i',p',e')$ among them we have
$j'\le2e+2$. By Table~\ref{tab:cases}, case (d) is impossible, and there is equality in the cases (a) and (b). In case
(b) this gives $i'=0$ and $p'=j'=2e+2$. So the step from $(i,p,e)$ to $(i',p',e')$ has one of the following types.
\begin{itemize}
\item[(A)] $i=0$, $p=e+1$ and $j'=2e+2$.
\item[(B)] $i>0$, $p=e+1$, $i'=0$ and $p'=2e+2$.
\item[(C)] $i'<i$ and $M'<M$.
\end{itemize}
Every step with $i=0$ has type (A), and $p=e+1$ holds in the types (A) and (B). The first run is $(0,2,1)$, because
$e_0=0$ gives $j_1\le2$, while $p_1\ge e_1+1\ge2$.

\begin{lemma}\label{lem:double}
Let $k\le T$, let the run with number $k$ be $(0,e+1,e)$, and let $2e+1\le m$. Then $k<T$, and the run with number
$k+1$ is $(0,2e+2,2e+1)$.
\end{lemma}

\begin{proof}
Since $e<m$, there is a next run $(i',p',e')$. The step to it has type (A), so $i'+p'=2e+2$. With \eqref{eq:length} we
get
\begin{equation}\label{eq:Mprime}
  M'=i'+e'\le i'+p'-1=2e+1 .
\end{equation}

\emph{We show that $i'=0$.} Suppose that $i'>0$. By \eqref{eq:length} we have $p'\ge e'+1\ge e+2$, so $1\le i'\le e$.
By \eqref{eq:Mprime} we have $e'\le2e<m$. So there is a run with number $k+2$, and since $i'>0$, the step to it has
type (B) or (C).

Suppose that it has type (B). Then $p'=e'+1$, so $M'=2e+1$, and the run with number $k+2$ is $(0,2p',e'')$ with
$e''>e'>e$. Let $q=p'-(e+1)=e+1-i'$, so that $1\le q\le e$. For every $s\in[0,q)$ the three runs give
\[
  x_s=x_{s+e+1},\qquad x_{s+e+1}=x_{s+e+1+p'},\qquad x_s=x_{s+2p'} .
\]
For the second equation note that $i'\le s+e+1<q+e+1=p'\le2e+1=M'$. So the letters at the positions $s+e+1+p'$ and
$s+2p'=(s+e+1+p')+q$ are equal for $q$ successive values of $s$. This contradicts \eqref{eq:square}.

Suppose that the step has type (C). As long as the following steps have type (C), the numbers $M_l$ decrease, so that
$e_l\le M_l<M'\le2e+1$. Then $e_l\le2e<m$, and there is a next run. This cannot go on forever, because $e_l$ increases
with $l$. So there is a run with a number $l\ge k+2$ and $M_l<M'$ from which the next step has type (A) or (B). Then
$p_l=e_l+1$, and
\[
  j_l=i_l+p_l=M_l+1\le M'\le2e+1<2e+2=j_{k+1} .
\]
This contradicts \eqref{eq:order}. So $i'=0$, and hence $p'=2e+2$.

\emph{We show that $e'=2e+1$.} By \eqref{eq:Mprime} we have $e'\le2e+1$. If $e'\le2e$, then $e'<m$, and there is a run
with number $k+2$. Since $i'=0$, the step to it has type (A). This gives $p'=e'+1\le2e+1$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unique}]
The first run is $(0,2,1)$. By Lemma~\ref{lem:double} and induction the run with number $k$ is $(0,2^k,2^k-1)$ for
$1\le k\le K$. So $\bx[0,2^k-1)=\bx[2^k,2^{k+1}-1)$ for these $k$. Let $v_k=\bx[0,2^k-1)$ for $0\le k\le K+1$, and let
$c_k$ be the letter of $\bx$ at position $2^k-1$ for $0\le k\le K$. Then $v_0$ is empty, and $v_{k+1}=v_k\,c_k\,v_k$
for $0\le k\le K$.

The letters $c_0,c_1,\dots,c_K$ are pairwise different. To see this, let $l<k$. The word $v_k$ ends with
$v_{l+1}=v_lc_lv_l$. If we had $c_k=c_l$, then the prefix $v_kc_k$ of $\bx$ would end with the square $v_lc_lv_lc_l$.
So if we give the name $k$ to the letter $c_k$, then $v_{K+1}$ becomes $Z_{K+1}$, the prefix of length $2^{K+1}-1$ of
the ruler word. This proves the first part of the theorem. If $\inrc_\bx(n)\le2n$ for all $n\ge1$, we can apply it to
every $K$, and $\bx$ is the ruler word up to the names of the letters. By Lemma~\ref{lem:ruler} the ruler word has
this property.
\end{proof}

The condition for $n=2^K-1$ is needed in Theorem~\ref{thm:unique}. The word that consists of the first $2^{K+1}-2$
letters of the ruler word and of new letters after them is squarefree and satisfies $\inrc_\bx(n)\le2n$ for all
$n\le2^K-2$, but its first new letter stands at a position where the ruler word has the letter $0$.

\section{Proof of Theorem~\ref{thm:growth}}\label{sec:growth}

We may assume that $0$ and $1$ are two letters of the given alphabet. We write $0^h$ for a word of $h$ zeros. A
\emph{block} of a word is a maximal factor of the form $0^h$ with $h\ge1$. The constants in $O$ and $\Theta$ may
depend on $d$.

\subsection{Words with small factor complexity}

Let $d\ge2$. The \emph{code} of a tuple $t=(t_1,\dots,t_{d-1})$ of positive integers is the word
\[
  C(t)=0^{t_1}1\,0^{t_2}1\cdots0^{t_{d-1}}1\,1
\]
of length $t_1+\dots+t_{d-1}+d$. For $M\ge1$ let $S_M$ be the set of these tuples with $\max\{t_1,\dots,t_{d-1}\}=M$,
and let $\Lambda_M$ be the product of the codes of all $t\in S_M$ in lexicographic order. Let
\[
  \bx=\Lambda_1\Lambda_2\Lambda_3\cdots,\qquad P_M=\Lambda_1\Lambda_2\cdots\Lambda_M .
\]
For $d=2$ this is the word $011\,0011\,00011\cdots$, and for $d=3$ it begins with the codes $01011$, $010011$, $001011$, $0010011$.

\begin{proposition}\label{prop:codes}
We have $\inrc_\bx(n)=\Theta(n^d)$ and $c_\bx(n)=\Theta(n^d)$.
\end{proposition}

\begin{proof}
In $P_M$ every tuple with entries in $\{1,\dots,M\}$ is coded exactly once. So $P_M$ has the length
$|P_M|=M^{d-1}\bigl(\frac12(d-1)(M+1)+d\bigr)=\Theta(M^d)$.

\emph{Upper bound for $\inrc_\bx$.} There is a block $0^{n+1}$ in $\Lambda_{n+1}$, and $0^n$ occurs in it at two
positions. So $\inrc_\bx(n)<|P_{n+1}|=O(n^d)$.

\emph{Lower bound for $\inrc_\bx$.} The word $11$ occurs in $\bx$ only at the ends of the codes, because every other
letter $1$ is followed by a $0$. So if $11\,C(t)$ is a factor of $\bx$, then $C(t)$ is here one of the codes from
which $\bx$ is built. Since $t$ is coded only once, $11\,C(t)$ occurs at most once in $\bx$. Let $q=(d-1)M+d$, the
largest length of a code in $P_M$. We claim that every factor $w$ of $P_M$ of length $2q+1$ contains a word
$11\,C(t)$. If $w$ begins before the last letter of a code, then it contains the end $11$ of this code and the whole
next code. If $w$ begins with the last letter of a code, then it contains the next two codes. This proves the claim.
So each of the $|P_M|-2q$ factors of length $2q+1$ of $P_M$ occurs only once in $\bx$, and
$\inrc_\bx(2q+1)\ge|P_M|-2q$. Here $q=\Theta(M)$ and $|P_M|=\Theta(M^d)$ with $d\ge2$. Since $\inrc_\bx$ is
non-decreasing, $\inrc_\bx(n)$ is at least a positive constant times $n^d$.

\emph{Factor complexity.} We have $c_\bx(n)\ge\inrc_\bx(n)$, so we need an upper bound. We fix $n$. At most
$|P_n|=O(n^d)$ different factors of length $n$ begin in $P_n$. Let $w\ne0^n$ be a factor of length $n$ that begins
after $P_n$. We call a block \emph{long} if it has at least $n$ zeros. The last code in $P_n$ is $C(n,\dots,n)$, and
every later code contains a long block too. Since $w$ does not contain a whole long block, it is a factor of a word
$0^g\,u\,0^{g'}$, where $0^g$ and $0^{g'}$ are two successive long blocks of $\bx$ and $u$ is the word between them.
It contains at most $n-1$ zeros of each of them, and so it is a factor of $0^n\,u\,0^n$.

We claim that $u$ contains at most $d-2$ blocks. This is clear if the two long blocks belong to the same code.
Otherwise they belong to successive codes $C(t)$ and $C(t')$. The first one is the last long block of $C(t)$, say the
block with number $h$, and the second one is the first long block of $C(t')$, say with number $h'$. So $u$ contains
$(d-1-h)+(h'-1)$ blocks, and we have to show that $h'\le h$. This is clear if $h=d-1$. Let $h<d-1$, and let $M$ be the
largest entry of $t$. Then $t_{d-1}<n\le M$. So the tuple $(t_1,\dots,t_{d-2},t_{d-1}+1)$ also belongs to $S_M$. It
follows directly after $t$ in the lexicographic order, so it is $t'$. Hence $t'_h=t_h\ge n$ and $h'\le h$.

The blocks of $u$ have less than $n$ zeros. Between them there is one letter $1$, or $11$ at the end of a code. So for
given $n$ there are only $O(n^{d-2})$ possible words $u$. Each of the words $0^n\,u\,0^n$ has length $O(n)$, and so
they have only $O(n^{d-1})$ different factors $w$ of length $n$. This gives $c_\bx(n)=O(n^d)$.
\end{proof}

For $d=1$ let $\bx=0100101001001\cdots$ be the Fibonacci word, the limit of the words $f_0=0$, $f_1=01$,
$f_{k+1}=f_kf_{k-1}$. It satisfies $c_\bx(n)=n+1$ and $\inrc_\bx(n)=\Theta(n)$ \cite[Theorem 10]{NR}.

\subsection{Insertion of other words}

Let $\bz$ be an infinite word over the given finite alphabet. We insert prefixes of $\bz$ into the word $\bx$ from the
last subsection, but so rarely that the function $\inrc$ does not change much. In order to control the factor
complexity we do this only at special positions, which we call \emph{good}. For $d\ge2$ these are the lengths
$|P_1|,|P_2|,|P_3|,\dots$, and for $d=1$ the lengths $|f_2|,|f_4|,|f_6|,\dots$ There is a positive integer $\gamma$
such that for every $n\ge1$
\begin{equation}\label{eq:good}
  \text{the words $\bx[g-n,g)$ and $\bx[g,g+n)$ are the same for all good positions $g\ge\gamma n^d$.}
\end{equation}
For $d\ge2$ we choose $\gamma$ with $|P_n|\le\gamma n^d$ for all $n$. Then $g=|P_M|$ with $M\ge n$, and
\eqref{eq:good} is true, because $P_M$ ends with $0^M11$ and is followed by a word that begins with
$(01)^{d-2}0^{M+1}$. For $d=1$ we take $\gamma=1$. Let $g=|f_k|\ge n$ with an even $k\ge2$. For even $k'\ge k$ the
word $f_{k'}$ ends with $f_k$. The word $\bx$ begins with $f_{k+2}=f_kf_{k-1}f_k$, and $f_{k-1}f_k$ and $f_kf_{k-1}$
differ only in their last two letters \cite[Lemma 11]{NR}. So $\bx[g,g+n)=\bx[0,n)$, because
$n\le|f_k|\le|f_{k-1}f_k|-2$.

Since the alphabet is finite, we can choose letters $z'_1,z'_2,\dots$ one after the other such that for every $n$
infinitely many prefixes of $\bz$ end with $z'_n\cdots z'_2z'_1$. Let $\ell_0=1$. For $r=1,2,\dots$ we choose a prefix
$Y_r$ of $\bz$ and a good position $\ell_r$ such that
\begin{equation}\label{eq:choice}
  Y_r\text{ ends with }z'_{\ell_{r-1}}\cdots z'_2z'_1\quad\text{and}\quad\ell_r\ge(\ell_{r-1}+|Y_1|+\dots+|Y_r|)^r .
\end{equation}
Let $\by$ arise from $\bx$ by inserting $Y_r$ directly before the letter $x_{\ell_r}$, for every $r\ge1$.

For $m\ge0$ let $b(m)$ be the sum of the lengths $|Y_r|$ over all $r$ with $\ell_r\le m$. Then $b(m)\le m$ by
\eqref{eq:choice}. The letter $x_m$ has the position $m+b(m)\le2m$ in $\by$, and the letters of $Y_r$ have positions
between $\ell_r$ and $2\ell_r-1$.

\begin{proof}[Proof of Theorem~\ref{thm:growth}: the factor complexity]
Since $|Y_r|\ge\ell_{r-1}$, every factor of $\bz$ is a factor of some $Y_r$. So $c_\bz(n)\le c_\by(n)$. For the upper
bound we fix $n$ and look at the factors of length $n$ at all positions of $\by$. There are at most $2\gamma n^d$
different ones at the positions less than $2\gamma n^d$, at most $c_\bx(n)=O(n^d)$ different ones that contain no
inserted letter, and at most $c_\bz(n)$ different ones that lie inside a word $Y_r$. In all other places the factor
contains, for some $r$, the first letter of $Y_r$ and the letter before it, or the last letter of $Y_r$ and the letter
after it. Here $\ell_r\ge\gamma n^d$, because otherwise the factor would begin at a position less than $2\gamma n^d$.
Let $r_0$ be the smallest $r$ with $\ell_r\ge\gamma n^d$. For $r=r_0$ there are less than $2n$ such places. Let
$r>r_0$. By \eqref{eq:choice} we have $|Y_r|\ge\ell_{r-1}\ge n$, $\ell_r-\ell_{r-1}\ge|Y_r|\ge n$ and
$\ell_{r+1}-\ell_r\ge|Y_{r+1}|\ge n$. So the factor is contained in $\bx[\ell_r-n,\ell_r)\,\bz[0,n)$ or in
$z'_n\cdots z'_1\,\bx[\ell_r,\ell_r+n)$. By \eqref{eq:good} these two words of length $2n$ do not depend on $r$.
Together we get $c_\by(n)\le c_\bz(n)+O(n^d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}: the function $\inrc_\by$]
Let $A\ge1$ be a constant and $n\ge\max\{A,\ell_d\}$. Then
\begin{equation}\label{eq:rare}
  \text{there is at most one $r$ with $n<\ell_r\le An^d$, and for this $r$ we have $|Y_r|\le n$.}
\end{equation}
Indeed, if $\ell_r>n$, then $r\ge d+1$, and $\ell_{r+1}\ge\ell_r^{r+1}>n^{d+1}\ge An^d$ by \eqref{eq:choice}. If also
$\ell_r\le An^d$, then $|Y_r|^r\le\ell_r\le An^d\le n^{d+1}\le n^r$.

Consider two factors of length $7n$ of $\bx$, or two such factors of $\by$, that end before the position $An^d$. We
divide each of them into seven pieces of length $n$. We say that $Y_r$ \emph{touches} a piece of $\bx$ if it is
inserted in the interior of this piece, and that it touches a piece of $\by$ if one of its letters lies in this piece.
The words $Y_r$ with $\ell_r\le n$ touch at most the first two pieces of each factor, because they are inserted into
$\bx$ at positions that are at most $n$, and their letters have positions less than $2n$ in $\by$. By \eqref{eq:rare}
at most one other word $Y_r$ touches one of the pieces, and it touches at most two pieces of each factor. Since
$2+2+2<7$, there is an $s\in\{0,\dots,6\}$ such that the pieces with number $s$ of both factors are not touched.

\emph{Upper bound.} Let $j=\inrc_\bx(7n)$, and let $i<j$ be the position with $\bx[i,i+7n)=\bx[j,j+7n)$. Then
$j+7n\le An^d$ with a constant $A$. For large $n$ we get two equal factors $\bx[i+sn,i+sn+n)$ and $\bx[j+sn,j+sn+n)$
that are not touched. They are also factors of $\by$, at two different positions that are at most $2(j+6n)$. So
$\inrc_\by(n)\le2An^d$.

\emph{Lower bound.} Let $j=\inrc_\by(7n)$, and let $i<j$ be the position with $\by[i,i+7n)=\by[j,j+7n)$. By the upper
bound $j+7n\le An^d$ with another constant $A$. For large $n$ we get two equal factors $\by[i+sn,i+sn+n)$ and
$\by[j+sn,j+sn+n)$ without inserted letters. They are also factors of $\bx$, at two different positions that are at
most $j+6n$. So $\inrc_\bx(n)\le\inrc_\by(7n)+6n$. For $d\ge2$ it follows that $\inrc_\by(7n)$ is at least a positive
constant times $n^d$ for all large $n$. Since $\inrc_\by$ is non-decreasing, we get $\inrc_\by(n)=\Theta(n^d)$.

For $d=1$ let $p=j-i$. We have $y_t=y_{t+p}$ for all $t\in[i,i+7n)$. If $4p\le n$, then the factor $\by[i+sn,i+sn+n)$
of the Fibonacci word $\bx$ begins with $wwww$ for a word $w$ of length $p$. But the Fibonacci word contains no fourth
power \cite{MP}. So $\inrc_\by(7n)=j\ge p>n/4$ for all large $n$, and again $\inrc_\by(n)=\Theta(n)$.
\end{proof}

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no other packages and run for less than a
minute. No proof uses them, but Theorems~\ref{thm:lower} and~\ref{thm:unique} were found with searches like the two in
the program \file{verify.py}, which go through all possibilities in small cases.

For Theorem~\ref{thm:lower} the program begins with a word in which all letters are different. For $n=N,N+1,\dots$ it
makes two factors of length $n$ at positions $i<j\le2n-1$ equal by identifying letters, in all possible ways, and
keeps the results that are squarefree. For $N=2,\dots,7$ nothing is left at $n=2N-1$, and at $n=2N-2$ only the example
$uau\cdots$ of Section~\ref{sec:lower} is left. For Theorem~\ref{thm:unique} it builds squarefree words letter by
letter, where a new letter is always allowed. For $K=1,\dots,5$ all words with $\inrc_\bx(n)\le2n$ for $n\le2^K-1$
have the same first $2^{K+1}-1$ letters. The program also tests Lemma~\ref{lem:steps} on random squarefree words and
the steps in Section~\ref{sec:growth} for small $n$.

The program \file{second\_check.py} shares no code with it. It tests Lemma~\ref{lem:steps} on all words that consist
of a squarefree word of length $9$ and of new letters, and it exchanges the methods of the two searches, for $N\le4$
and $K\le4$.

\section{Open questions}\label{sec:open}

The estimates in \cite[Section 7]{NR} show that the words over five and over three letters there satisfy
$\inrc_\bx(n)\le2n+O(\log n)$. By Theorem~\ref{thm:unique} no squarefree word over a finite alphabet satisfies
$\inrc_\bx(n)\le2n$ for all $n$. Is there a squarefree word over a finite alphabet for which $\inrc_\bx(n)-2n$ is
bounded from above?

What is the infimum of $\limsup\inrc_\bx(n)/n$ over all infinite cubefree words? For squarefree words it is $2$, and
for words without fourth powers it is $1$, because of \cite[Theorem 2.3]{BK} and the Fibonacci word.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author
takes full responsibility for the contents.


\begin{thebibliography}{99}
\raggedright

\bibitem{BK}
Y. Bugeaud and D. H. Kim, A new complexity function, repetitions in Sturmian words, and irrationality exponents of
Sturmian numbers, \emph{Trans. Amer. Math. Soc.} \textbf{371} (2019), 3281-3308.
\href{https://arxiv.org/abs/1510.00279v3}{arXiv:1510.00279v3}, whose numbering we use.

\bibitem{Ca}
T. Cappallo, First repetitions and two sharp thresholds for factor complexity, preprint, version 2, 16 December 2026.
\href{https://hexagonmath.org/2612.01802}{hexagon:2612.01802}.

\bibitem{GS}
M. Guay-Paquet and J. Shallit, Avoiding squares and overlaps over the natural numbers, \emph{Discrete Math.}
\textbf{309} (2009), 6245-6254. \href{https://arxiv.org/abs/0901.1397}{arXiv:0901.1397}.

\bibitem{MPV}
K. Medkov\'a, E. Pelantov\'a, and \'E. Vandomme, On non-repetitive complexity of Arnoux-Rauzy words, \emph{Discrete
Appl. Math.} \textbf{285} (2020), 423-433. \href{https://arxiv.org/abs/2002.12593}{arXiv:2002.12593}.

\bibitem{MP}
F. Mignosi and G. Pirillo, Repetitions in the Fibonacci infinite word, \emph{RAIRO Theor. Inform. Appl.} \textbf{26}
(1992), 199-204. \href{https://doi.org/10.1051/ita/1992260301991}{doi:10.1051/ita/1992260301991}.

\bibitem{Mo}
T. K. S. Moothathu, Eulerian entropy and non-repetitive subword complexity, \emph{Theoret. Comput. Sci.} \textbf{420}
(2012), 80-88. \href{https://doi.org/10.1016/j.tcs.2011.11.013}{doi:10.1016/j.tcs.2011.11.013}.

\bibitem{NR}
J. Nicholson and N. Rampersad, Initial non-repetitive complexity of infinite words, \emph{Discrete Appl. Math.}
\textbf{208} (2016), 114-122. \href{https://arxiv.org/abs/1507.08206v3}{arXiv:1507.08206v3}, whose numbering we use.

\bibitem{Pe}
J. Peltom\"aki, Initial nonrepetitive complexity of regular episturmian words and their Diophantine exponents,
\emph{European J. Combin.} \textbf{118} (2024), 103942. \href{https://arxiv.org/abs/2103.08351}{arXiv:2103.08351}.

\end{thebibliography}
\end{document}